\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,enumitem,booktabs}
\usepackage{xcolor}
\definecolor{links}{RGB}{22,59,109}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Reconstructing a distant plaquette from spin-glass overlaps},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, inverse Ising problem, spin-glass overlaps, plaquette frustration, sample complexity, Hellinger distance}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Var}{Var}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\versionline}{\small Version 1 \quad \href{https://doi.org/10.5281/zenodo.25911727}{doi.org/10.5281/zenodo.25911727}}
\allowdisplaybreaks[1]
\title{Reconstructing a distant plaquette\\from spin-glass overlaps}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\\
\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad
\href{https://orcid.org/0000-0002-6999-3691}{ORCID 0000-0002-6999-3691}}
\date{January 2027\\[3pt]\versionline}

\begin{document}
\maketitle
\begin{abstract}
Consider a zero-field Ising spin glass on the cubic lattice with independent fair bond signs. How many equilibrium samples reveal the product of the signs around a square if we observe only overlaps with a shared reference on two layers at distance $R$ and $R+1$? Let $k_*(\beta,R)$ be the least number of overlaps giving mean error at most $1/4$ on a finite patch, uniformly in sufficiently large free boxes. Both the lower and upper limits of $R^{-1}\log k_*(\beta,R)$ as $R\to\infty$ are $4\log(1/\beta)+o(1)$ as $\beta\downarrow0$. The lower bound allows all raw spins above the cut and all but one bond sign. For the upper bound a patch of radius $O(R)$ suffices. The proof tracks the even part of a layer interaction and tests the resulting separation of conditional laws. A Hellinger bound for the law of an entire layer gives an exponential lower bound whenever $\mu_3\tanh^2\beta<1$, where $\mu_3$ is the cubic self-avoiding walk growth constant.
\end{abstract}

\section{What can two distant layers reveal?}

Put an independent fair sign $J_{uv}$ on each nearest-neighbor edge of a rectangular box in $\Z^3$. Conditional on these signs, give a spin configuration $\sigma$ probability proportional to
\[
 \exp\!\left(\beta\sum_{uv}J_{uv}\sigma_u\sigma_v\right),
 \qquad \sigma_u\in\{-1,1\},\qquad 0<\beta<\infty .
\]
Only edges inside the box enter this sum. A square with negative bond product is frustrated. Whatever values its four spins take, at least one edge must be unsatisfied. We ask whether a distant observer can tell if a specified square is frustrated.

Let $F$ be the product of the four bonds around $\{0,1\}^2$ at height zero. Take $k+1$ independent samples $\sigma^0,\ldots,\sigma^k$ given $J$. The observer knows $\beta$ and sees
\[
 X^i_v=\sigma^0_v\sigma^i_v,\qquad 1\le i\le k,
\]
on a finite patch of the two horizontal layers at heights $R$ and $R+1$, with $R\ge1$. The signs $J$ and the reference $\sigma^0$ are hidden. All samples use the same bonds.

To see why a product of signs is a natural target, change every spin at $v$ in every sample by the same factor $\epsilon_v=\pm1$ and change $J_{uv}$ to $J_{uv}\epsilon_u\epsilon_v$. This preserves the joint law and every observation. By choosing one $\epsilon_v=-1$ one can reverse a given bond. Its individual sign therefore remains fair even with the data. In a product around a square, each factor $\epsilon_v$ occurs twice. This cancellation leaves open the possibility of recovering $F$.

Xu used this possibility to study reflection positivity in the cubic spin glass \cite[Sections~2--5]{XuTomo}. His argument gauges the reference to the all-plus configuration, identifies bonds up to gauge from local conditional probabilities, and inverts successive layers. It gives reconstruction at each fixed distance as the number of samples grows. We study the dependence of that number on distance.

\subsection{The cost of distance}

Let $k_*(\beta,R)$ be the least $k$ for which a finite patch and a rule based on its $k$ overlaps give $\Prob(\widehat F\ne F)\le1/4$ in every free box with all faces sufficiently far from the target. The probability averages the disorder and the samples. The patch and rule can depend on $R$ and $\beta$. The high-temperature bounds also hold if only centered boxes are required. Write
\[
 a_-(\beta)=\liminf_{R\to\infty}\frac{\log k_*(\beta,R)}R,\qquad
 a_+(\beta)=\limsup_{R\to\infty}\frac{\log k_*(\beta,R)}R .
\]
Our principal result, Theorem~\ref{lay:main}, gives
\begin{equation}\label{eq:headline}
 \lim_{\beta\downarrow0}\bigl(a_\pm(\beta)-4\log(1/\beta)\bigr)=0 .
\end{equation}
The two rates are bounded separately at fixed $\beta$. Their equality for each sufficiently small $\beta$ is left undecided. The small explicit range $\beta\le10^{-7}$ keeps the estimates simple. It has no proposed physical significance.

\subsection{Why the exponent is four}

A hidden bond couples two spins. Summing out the spins below a horizontal plane gives an effective interaction on that plane, invariant under a simultaneous spin flip. Its first nonconstant terms involve pairs. Transmitting a pair through a vertical step in the linearized recursion multiplies its coefficient by $\tanh^2\beta$. Over $R$ steps this suggests a signal on the scale $\beta^{2R}$. Resolving a small change of probability with independent samples typically costs the inverse square of that change. Together these calculations suggest \eqref{eq:headline}. A related doubling of the decay rate for fixed even observables occurs in ferromagnets \cite{OV}. Here the observed set may grow without bound and the signs of the interactions are unknown.

Two different estimates make this argument work. To bound the information in one sample, vary one bond continuously and follow the derivative of the effective interaction. Summing absolute values over the entire layer costs a factor close to $\tanh^2\beta$ per step. The estimate holds even when every other bond and the raw spins on and above the layer are supplied to the observer. To build a decoder, compare two sign patterns that disagree on the target product. A discrepancy in a pair coefficient survives layer transfer, and the two observed layers permit a local conditional test for it. A finite list of comparisons handles the unknown bonds. We bound the number of samples without attempting to minimize the running time.

Section~\ref{sec:hell} gives a separate lower bound for a wider temperature range by extending Xu's scalar path argument \cite{XuPath} to a distance between whole probability laws. Section~\ref{inv:section} gives explicit bounds for an inversion at every finite positive temperature. The coarse bound $\log k=O_\beta(R^3)$ is already suggested by Xu's tensor inverse \cite[Lemma~3.1 and Proposition~4.1]{XuTomo}. At depth $j$ an inverse on $O(j^2)$ sites incurs an exponential cost in that area. We give a construction with signed scores that avoids conditioning on a prescribed separator configuration. Finally Section~\ref{inv:cutsection} gives a linear lower bound when the decoding guarantees hold at translated targets in one system. The proof uses a boundary entropy argument related to \cite{Wolf,PeiCut}.
\section{The high-temperature sample cost}\label{lay:section}

The linear part of one vertical step multiplies a pair interaction
by $\tanh^2\beta$. Detecting a signal of size $(\tanh\beta)^{2R}$
against sampling fluctuations of order $k^{-1/2}$ suggests a cost
of $(\tanh\beta)^{-4R}$ samples. To quantify the corrections, put
\begin{equation}\label{lay:constants}
\begin{aligned}
 t&=\tanh\beta, & a&=\tfrac14\log(1/\beta),\\
 M_0&=8e^2\beta, & M_a&=8e^2\beta^{3/4},\\
 q&=t^2\left(1+\frac{8e^2 M_0}{1-8M_0}\right),
 &\gamma&=1-2e^2\big[(1-8M_a)^{-2}-1\big].
\end{aligned}
\end{equation}
All logarithms here are natural.

\begin{theorem}\label{lay:main}
Take independent fair signs on the cubic lattice in zero field.
For the horizontal plaquette $\{0,1\}^2$ at height zero, let
$k_*(\beta,R)$ be the least number of shared-reference overlaps
giving mean error at most $1/4$ on some finite patch at heights
$R,R+1$, uniformly in sufficiently large free rectangular boxes.
For $0<\beta\le 10^{-7}$,
\begin{equation}\label{lay:rates}
 -2\log q
 \le \liminf_{R\to\infty}\frac{\log k_*(\beta,R)}{R}
 \le \limsup_{R\to\infty}\frac{\log k_*(\beta,R)}{R}
 \le -2\log(\gamma t^2).
\end{equation}
Both the lower and the upper limit equal $4\log(1/\beta)+o(1)$ as
$\beta\downarrow0$.
\end{theorem}

We prove two finite-volume estimates. Throughout the section
$R\ge1$ is an integer and $0<\beta\le10^{-7}$.
The bonds have unit magnitude, the field is zero and the boxes are
rectangular with free boundary.

\begin{proposition}[One hidden edge]\label{lay:lower}
Suppose the signs are independent and fair. In any box containing the
plaquette and reaching height $R$, reveal every sign except that of
one fixed target edge. Also reveal all spins at heights $z\ge R$ in
$m=k+1$ independent Gibbs draws given the signs. Conditional on any
values of the revealed signs, every estimator of the plaquette
product has error at least
\[
 \frac{1-\beta\sqrt m\,q^R}{2}.
\]
In boxes reaching $R+1$, error at most $1/4$ from $k$ overlaps
on any patch at $R,R+1$ requires
\begin{equation}\label{lay:necessary}
 k+1\ge \frac{q^{-2R}}{4\beta^2}.
\end{equation}
\end{proposition}

\begin{proposition}[Two observed layers]\label{lay:upper}
Set
\begin{equation}\label{lay:geometry}
\begin{aligned}
 s&=20(R+1), & S&=40(R+1), & B&=441(R+1)^2,\\
 \lambda&=\beta^{5/4}(\gamma t^2)^R, &
 \varepsilon&=\frac{\lambda}{32B}, &
 N&=2^{3(2S+1)^3}.
\end{aligned}
\end{equation}
There is a single estimator on the patch
$[-s,s]^2\times\{R,R+1\}$ with error at most $1/4$
in every box containing $[-S,S]^3$, conditional on every choice of
bond signs and reference spins. It uses
\begin{equation}\label{lay:sufficient}
 k=\left\lceil 32\varepsilon^{-2}\log(8N^2)\right\rceil
   =O_\beta\big((R+1)^7(\gamma t^2)^{-2R}\big)
\end{equation}
overlaps. The bound concerns the number of samples. The estimator
may require enumerating all bond configurations in the cube.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{lay:main} from the propositions]
We have $0<q<1$ and $0<\gamma<1$ in this range.
At fixed $\beta$, \eqref{lay:necessary} forces $k_*$ to diverge,
so replacing $\log(k_*+1)$ by $\log k_*$ leaves both rates unchanged.
The polynomial in \eqref{lay:sufficient} contributes zero to the
rate, giving \eqref{lay:rates}. Since $t/\beta=1+O(\beta^2)$,
expanding \eqref{lay:constants} gives
\begin{align*}
 -2\log q
   &=4\log(1/\beta)-128e^4\beta+O(\beta^2),\\
 -2\log(\gamma t^2)
   &=4\log(1/\beta)+512e^4\beta^{3/4}+O(\beta^{3/2}).
\end{align*}
This gives the additive $o(1)$ after taking the large-$R$ limits.
Existence of a common rate at fixed $\beta$ remains undecided by
these estimates.
\end{proof}

The two propositions require different comparisons. With one hidden
edge we can bound the \emph{total} change in a layer law independently
of the layer area. For reconstruction we must distinguish any two
assignments giving opposite products, even when they disagree
throughout the box. We track a row of pair interactions near the
target and show that later changes of signs cannot erase its signal.
Both arguments start from the same expansion.

\subsection{Integrating out a layer}\label{lay:transform}

For a fixed reference $\rho$ and signs $J$, the overlap spins
$x_v=\rho_v\sigma_v$ form a Gibbs draw with signs
$K_{uv}=J_{uv}\rho_u\rho_v$. This is the reference gauge
of Xu~\cite[\S2]{XuTomo}, obtained by substituting
$\sigma_v=\rho_v x_v$ in the exponent. The additional replicas
remain independent given $J,\rho$. A second change of spin variables
fixes all sites at $z\ge R$ and makes every vertical bond from $j-1$
to $j$ positive for $j\le R$. Starting at height $R$, choose the
spin flips successively down each column. Every cycle product is
unchanged because each vertex factor occurs twice. For raw spins
we use just the second change, which depends only on vertical signs.

Write $D$ for the horizontal cross section, $b$ for the bottom height,
and $x_A=\prod_{i\in A}x_i$ for $A\subseteq D$. The monomials form an
orthogonal basis under uniform spins. We represent a log weight $F$
by its nonconstant coefficients $F_A$ in this basis, always choosing
its constant coefficient to be zero. All interactions are even
($|A|$ even) by spin reversal. Let $H_j$ be the horizontal interaction
in layer $j$, with coefficient $\beta$ times the gauged bond sign on
each nearest-neighbour pair. The log weight $F_j$ at height $j$ after
summing over all lower sites in the subsystem $z\le j$ satisfies
\begin{equation}\label{lay:recursion}
 F_b=H_b,\qquad F_j=H_j+\Phi(F_{j-1})\quad (b<j\le R),
 \qquad \Phi(F)(x)=\log\E_x e^{F(y)}
\end{equation}
modulo constants. Here $\E_x$ makes the $y_i$ independent with means
$t x_i$, since $e^{\beta x_i y_i}/(2\cosh\beta)=(1+t x_i y_i)/2$.
Discarding a constant in $F$ changes the next log weight by a constant.

Use the horizontal sup distance for all diameters and distances.
For $\alpha\in\{0,a\}$ introduce the local norms
\[
 U_\alpha(F)=\max_{i\in D}\sum_{A\ni i}
       e^{|A|+\alpha\operatorname{diam} A}|F_A|.
\]
We measure a difference $h$ either by its total mass $V$ or by a
weighted row maximum $W$,
\begin{equation*}
 V(h)=\sum_{A\ne\varnothing}e^{|A|}|h_A|,\qquad
 W(h)=\max_{i\in D}w_i\sum_{A\ni i}e^{|A|}|h_A|,
 \qquad w_i=e^{-a|i|_\infty}.
\end{equation*}
The weight in $W$ favours sites near the origin. Denote by $\Pi_2$
and $\Pi_{\ge4}$ the projections onto pairs and onto sets of size
at least four. The linear term of $\Phi$ is
$(Lh)_A=t^{|A|}h_A$.

\begin{lemma}[Layer estimates]\label{lay:estimates}
For even interactions $F,h$, if $U_\alpha(F)\le M_\alpha$ then
\begin{equation}\label{lay:local}
 U_\alpha(\Phi(F))\le\frac{(et)^2 M_\alpha}{1-8M_\alpha}.
\end{equation}
Under the hypothesis with $\alpha=0$,
\begin{equation}\label{lay:total}
 V(D\Phi(F)h)\le q V(h).
\end{equation}
Under the hypothesis with $\alpha=a$,
\begin{align}
 W((D\Phi(F)-L)h)
   &\le (et)^2\big[(1-8M_a)^{-2}-1\big]W(h),\label{lay:weighted}\\
 W(\Pi_{\ge4}D\Phi(F)h)
   &\le (et)^4(1-8M_a)^{-2}W(h).\label{lay:higher}
\end{align}
\end{lemma}

\begin{proof}
\emph{Cumulants.}
The degree-$n$ term of the Taylor series for $\log\E_x e^{F(y)}$ is
\[
 \frac{1}{n!}\sum_{A_1,\ldots,A_n}
   \Big(\prod_{v=1}^n F_{A_v}\Big)
      \kappa_x(y_{A_1},\ldots,y_{A_n}),
\]
where the $A_v$ are nonempty and even. Join labels $u,v$ in a graph
$G$ whenever $A_u\cap A_v\ne\varnothing$, keeping distinct labels
for repeated sets. Let $C=A_1\triangle\cdots\triangle A_n$ and let
$\tau(G)$ count spanning trees, with count one for a single vertex.
We use the connected-refinement argument of
\cite[Corollary~9.14 and Lemma~9.18]{FMN} for the factor
$2^{n-1}\tau(G)$. Retaining $t^{|C|}$ in each product of moments
before summing over trees gives
\begin{equation}\label{lay:cumulant}
 \kappa_x(y_{A_1},\ldots,y_{A_n})=c\,x_C,\qquad
 |c|\le t^{|C|}2^{n-1}\tau(G).
\end{equation}

Indeed, expanding the logarithm gives a sum over partitions $\pi$
of the labels, with coefficient $(-1)^{|\pi|-1}(|\pi|-1)!$
multiplying the product of the block moments. For a block $B'$ the
moment is $t^{|C_{B'}|}x_{C_{B'}}$, where
$C_{B'}=\triangle_{v\in B'} A_v$. Every product has monomial $x_C$
and scalar at most $t^{|C|}$ since $\sum_{B'\in\pi}|C_{B'}|\ge |C|$.
Splitting each block into the connected components it induces in $G$
preserves that product by independence on disjoint sets of sites.

For a fixed resulting partition $\eta$, the admissible mergers group
its blocks into independent sets of the simple quotient $G/\eta$.
The sum of their coefficients is the linear coefficient of the
chromatic polynomial of $G/\eta$. Indeed, a partition into $l$
independent sets contributes $z(z-1)\cdots(z-l+1)$ for $z$ colours,
whose linear coefficient is $(-1)^{l-1}(l-1)!$.
The absolute value of the linear coefficient is at most $\tau(G/\eta)$.
For disconnected graphs it vanishes by divisibility by $z^2$.
For connected graphs use deletion and contraction, starting with a
single vertex. The colouring polynomial is the deleted polynomial
minus the contracted polynomial, by separating equal and unequal
endpoint colours after deletion. Spanning trees split according to
whether they use the edge, and simplifying parallel edges after
contraction can only decrease their count.

Finally, $\sum_\eta\tau(G/\eta)\le 2^{n-1}\tau(G)$. For each
partition into connected blocks fix spanning trees within the blocks
and a representative original edge for every quotient edge. Lift a
quotient tree to a tree of $G$ using these choices and mark its
interblock edges. Cutting the marked edges recovers the blocks and
projecting those edges recovers the quotient tree. This injection
proves \eqref{lay:cumulant}.

\emph{Choosing the root.}
For a nonconstant output, $C$ is even and nonempty. Thus
$e^{|C|}t^{|C|}\le(et)^2$ since $et<1$. The projection in
\eqref{lay:higher} improves this to $(et)^4$. Having extracted this
factor, we may sum over larger families of input tuples.
Orient each spanning tree in \eqref{lay:cumulant} away from a root.
Differentiation marks one input, replacing its factor $F_{A_v}$
by $h_{A_v}$. The choice of root depends on the norm.

For \eqref{lay:local} fix an output row $i$. Since $i\in C$,
some input set contains $i$. Allow all $n$ choices of such a root,
requiring it to contain $i$. Along the tree, intersecting sets give
$\operatorname{diam} C\le\sum_v\operatorname{diam} A_v$,
so the input weights absorb the output diameter weight.

For \eqref{lay:total} use the marked input itself as the root.
There are $n$ choices and the root set is unrestricted. This is how
we avoid a factor of $|D|$ in the derivative bound.

For \eqref{lay:weighted} and \eqref{lay:higher} fix an output row
$i$ as for \eqref{lay:local}. Allow $n$ choices for the root and
another $n$ choices for the mark, including the root.

\emph{Summing the trees.}
On every parent-child edge choose an intersection site of the two
sets, allowing overcounting. This site is the child's anchor, a site
its set must contain. A root with a prescribed row has anchor $i$.
In the weighted derivative estimates, if $j$ is the anchor at the
mark, the distance from $i$ to $j$ is bounded by the sum of the
diameters along the path up to, but excluding, the mark. Therefore
\[
 w_i\le w_j\prod_{v\text{ a strict ancestor of the mark}}
                   e^{a\operatorname{diam} A_v}.
\]
All diameter weights here belong to unmarked inputs, leaving only
$w_j$ for the factor $h$.

At a vertex with $d$ children and set $A$ there are at most $|A|^d$
choices of the children's anchors. The inequality $|A|^d\le d!e^{|A|}$
bounds the sum at a fixed anchor by $d!U_\alpha(F)$ for an unmarked
vertex, using $\alpha=0$ for \eqref{lay:total} and $\alpha=a$ in
the weighted derivatives. The anchored mark costs at most $d!W(h)$
including $w_j$, and the unrestricted mark in \eqref{lay:total}
costs at most $d!V(h)$. These bounds apply from leaves to root
uniformly in the prescribed anchors.

For a fixed root label, the sum of $\prod_v d_v!$ over rooted
labelled trees is at most $4^{n-1}(n-1)!$. Ordering each vertex's
children gives plane rooted trees, whose shapes are encoded by
the $2(n-1)$ down and up steps of a depth-first traversal. There
are $(n-1)!$ ways to label the nonroot vertices.
Combining this count with $2^{n-1}/n!$ and the root and mark
choices above gives the following bounds at order $n$ in the
original expansion,
\begin{align*}
 U_\alpha(\Phi_n(F)) &\le (et)^2\,8^{n-1}M_\alpha^n,\\
 V(D\Phi_n(F)h) &\le (et)^2(8M_0)^{n-1}V(h),\\
 W(D\Phi_n(F)h) &\le (et)^2 n(8M_a)^{n-1}W(h).
\end{align*}
Here $\Phi_n$ omits the constant coefficient. For $\Pi_{\ge4}$ the
last estimate holds with $(et)^4$ in place of $(et)^2$.
At $n=1$ the derivative is exactly $L$, so $V(Lh)\le t^2 V(h)$.
Adding the terms $n\ge2$ yields the multiplier
$t^2+(et)^2\,8M_0/(1-8M_0)=q$ in \eqref{lay:total}.
Summing the first line gives \eqref{lay:local}. Summing the last
line for $n\ge2$ gives \eqref{lay:weighted}, and summing its
projected version for $n\ge1$ gives \eqref{lay:higher}.

For convergence, the constant coefficient can be bounded by
anchoring the first input at any site of $D$ and omitting the
output factor, at a cost of at most $|D|$ in the tree estimate.
Thus the full series converges absolutely for $8U_\alpha(F)<1$.
Scaling $F$ by a complex scalar $z$ gives a disk of convergence
of radius greater than one. The exponential of the series agrees
with $\E_x e^{zF(y)}$ near zero, hence throughout that disk by
analytic uniqueness. On the real segment to one the series is
real and gives the logarithm. The differentiated nonconstant
series converges locally uniformly by the same majorants on
smaller norm balls, justifying termwise differentiation in this
finite-dimensional space.
\end{proof}

For later use, $e^2<8$ and $\beta^{3/4}<6\cdot10^{-6}$ imply
$M_0<10^{-5}$ and $M_a<1/2500$. In particular
\begin{equation}\label{lay:small}
 0<q<2t^2<1,\qquad \gamma>\tfrac34,\qquad
 \frac{2e^4t^2}{(1-8M_a)^2}<\tfrac12,\qquad
 \frac{(et)^2}{1-8M_a}<\tfrac12.
\end{equation}
Every site has at most four horizontal neighbours, so
$U_\alpha(H_j)\le4e^2\beta e^\alpha=M_\alpha/2$. By
\eqref{lay:recursion} and \eqref{lay:local} we get
$U_\alpha(F_j)\le M_\alpha$ at every step. Each norm ball is
convex, so the derivative estimates hold along every segment
between two such interactions.

\subsection{Testing one hidden edge}\label{lay:oracle}

\begin{proof}[Proof of Proposition~\ref{lay:lower}]
Fix the revealed signs and denote the two hypotheses by $+$ and $-$.
The same vertical gauge works for both. They still differ on just
one horizontal edge, possibly with its two values interchanged.
For $h_j=F_j^+-F_j^-$, the interactions below height zero agree,
so $h_0$ consists of a single pair term of magnitude $2\beta$,
also when $b=0$. At every later step $H_j$ cancels.
Integrating \eqref{lay:total} along the segment between the previous
interactions at each step gives
\[
 V(h_R)\le q^R V(h_0)=2e^2\beta q^R,\qquad
 \sup_x |h_R(x)|\le e^{-2}V(h_R)\le 2\beta q^R.
\]
We used the zero-constant representative and the fact that every
remaining monomial has degree at least two.

Let $P_\pm$ be the respective one-draw laws of all raw spins at
$z\ge R$. Every interaction involving a site above $R$ is common.
Thus $dP_+/dP_-$ is proportional to $e^{h_R(x)}$, where $x$
denotes layer $R$. For $0\le u\le1$ let $P_u$ be the normalized
tilt of $P_-$ by $e^{u h_R(x)}$. Differentiating each mass of
$P_u^{\otimes m}$ multiplies it by
\[
 \sum_{r=1}^m \big[h_R(x^{(r)})-\E_{P_u} h_R\big].
\]
This sum has mean zero and variance $m\Var_{P_u}(h_R)$ under the
product law. Integrating the derivative and bounding the absolute
first moment of the sum by its standard deviation gives
\[
 \operatorname{TV}(P_+^{\otimes m},P_-^{\otimes m})
 \le \frac12\int_0^1\sqrt{m\Var_{P_u}(h_R)}\,du
 \le \beta\sqrt m\,q^R .
\]
The two hypotheses remain equiprobable and give opposite plaquette
products. The difference of the probabilities of deciding $+$
under the two hypotheses is at most this total variation, giving
the stated conditional error bound. Averaging preserves the bound.
The $k$ overlaps are functions of the $m=k+1$ raw draws on the
revealed side. Applying the bound to those functions yields
\eqref{lay:necessary}.
\end{proof}

\subsection{Persistence of a pair discrepancy}\label{lay:persistence}

We turn to Proposition~\ref{lay:upper}. First compare arbitrary
assignments of signs in the free cube $[-S,S]^3$. Each assignment
represents a possible law of the overlap spins after the reference
gauge. We may choose the vertical gauge separately for each one
because it fixes the observations. For their respective interactions
$F_j,G_j$ put $h_j=F_j-G_j$. For an even interaction $h$ abbreviate
\[
 P(h)=W(\Pi_2 h),\qquad Q(h)=W(\Pi_{\ge4}h).
\]
Here and below $h_{ij}$ for a coefficient of $h$ means
$h_{\{i,j\}}$.

\begin{lemma}\label{lay:propagate}
At every height from $-S$ through $R$ we have $Q(h_j)\le P(h_j)$.
For $j>-S$ in this range, $P(h_j)\ge\gamma t^2 P(h_{j-1})$.
If the target products are opposite, then
\begin{equation}\label{lay:signal}
 P(h_R)\ge e^2\lambda.
\end{equation}
\end{lemma}

\begin{proof}
At the bottom only pair terms occur. Suppose $h=F-G$ at one height
satisfies $Q(h)\le P(h)$. Then $W(h)\le2P(h)$.
For $c=\Phi(F)-\Phi(G)$, integrate \eqref{lay:weighted} and
\eqref{lay:higher} along the segment from $G$ to $F$. Since $L$
acts on pairs by $t^2$, we obtain
\begin{align*}
 P(c)&\ge t^2 P(h)-2(et)^2\big[(1-8M_a)^{-2}-1\big]P(h)
       =\gamma t^2P(h),\\
 Q(c)&\le 2(et)^4(1-8M_a)^{-2}P(h)\le \tfrac12 t^2 P(h).
\end{align*}
The next horizontal interactions add only pair coefficients equal
to $0$ or $\pm 2\beta$. By \eqref{lay:local}, at every pair
\[
 |c_{ij}|\le 2(et)^2 M_a/(1-8M_a)<\beta .
\]
Adding $\pm2\beta$ makes the absolute coefficient larger than
$\beta$ and hence larger than $|c_{ij}|$. Consequently no pair row
decreases, while the higher terms stay unchanged. Since
$\gamma>3/4$, this proves both inductive inequalities.

Opposite products require a change on at least one gauged target
edge at height zero. Its coefficient difference then exceeds
$\beta$ in magnitude. Both endpoint weights are at least
$e^{-a}=\beta^{1/4}$, giving $P(h_0)\ge e^2\beta^{5/4}$.
Another $R$ steps give \eqref{lay:signal}.
\end{proof}

\subsection{Separation on a finite patch}\label{lay:separation}

The pair discrepancy concerns coefficients of log weights. To test
with finitely many samples we need a difference of probabilities.
We first use conditional means on the two full layers to isolate
the pair terms. The second observed layer lets us account for any
difference of the vertical signs just above the first one.

\begin{lemma}\label{lay:patch}
For any two assignments in the free cube with opposite target
products, the corresponding patch laws $p,p'$ satisfy
\begin{equation}\label{lay:tv}
 \operatorname{TV}(p,p')\ge\varepsilon .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Locating the row.}
Write $h=h_R$ and take $i$ attaining the maximum in $P(h)$. Then
\[
 A_i=\sum_{j\ne i}|h_{ij}|=e^{-2}P(h)/w_i,
 \qquad w_i A_i\ge\lambda,\qquad A_i\le 2M_a e^{-2}<1 .
\]
Since $t\ge\beta/2$ and $\beta^{1/4}\le1/32$,
$\gamma t^2\ge\beta^2/8\ge\beta^{9/4}$.
Thus $w_i=\beta^{|i|_\infty/4}>\lambda\ge\beta^{(9R+5)/4}$,
so $|i|_\infty<9R+5$. Let $\ell=10(R+1)$ and
$I=\{j\in D:0<|j-i|_\infty\le\ell\}$. This neighbourhood lies
inside the observed square and $|I|\le B$. We will use
\begin{equation}\label{lay:tail}
 \frac{e^{-a\ell}}{\lambda}
 \le \beta^{(R+5)/4}\le 32^{-R-5},
 \qquad 16B\le 32^{R+5},
\end{equation}
where the last inequality follows from $(R+1)^2\le4^R$.
The diameter weight in $U_a$ and the bound $Q(h)\le P(h)$ give
\begin{align}
 \sum_{j\notin I,\,j\ne i}|h_{ij}|
   &\le 2M_a e^{-2}e^{-a\ell}\le\lambda/100,\label{lay:far}\\
 \sum_{C\ni i,\,|C|\ge4} (|C|-1)|h_C|
   &\le 3e^{-4} Q(h)/w_i\le (3/e^2)A_i.\label{lay:remainder}
\end{align}
For the latter bound we used $(d-1)e^{-d}\le3e^{-4}$ for $d\ge4$.

\emph{Isolating pairs.}
Write $\mu,\nu$ for the two full two-layer laws, with spins $x$ at
$R$ and $u$ at $R+1$. Under $\mu$ the conditional mean of $x_i$
given all other spins of these two layers is $\tanh b_i$, where
\[
 b_i=\beta K_{i,\uparrow}u_i+
        \sum_{C\ni i}(F_R)_C x_{C\setminus\{i\}}.
\]
Here $K_{i,\uparrow}$ is the sign on the bond from $i$ to its
upper neighbour. Summing out the sites above $R+1$ produces a
factor depending only on $u$. Under $\nu$ write $b_i'$ for the
corresponding field with its own vertical sign and $G_R$.
Each field lies in $[-6\beta,6\beta]$. Indeed, given all other
spins of the cube, a one-site mean has magnitude at most
$\tanh(6\beta)$, and the same bound holds after averaging over
unobserved spins.

For $j\in I$ let $m_j$ be the $\mu$-conditional mean of $x_j$
given all other spins of the two layers. Use the score
\[
 Z=\sum_{j\in I}\operatorname{sgn}(h_{ij})
               \frac{x_j-m_j}{1-m_j^2},
 \qquad \operatorname{sgn}(0)=0 .
\]
Since $|m_j|\le\tanh(6\beta)<1/2$, each fraction has magnitude at
most $1/(1-|m_j|)\le2$ and $|Z|\le 2B$.
For every function $f$ of the coordinates other than $x_j$,
conditioning on those coordinates gives
\[
 \E_\mu\left[\frac{x_j-m_j}{1-m_j^2} f\right]=0,\qquad
 \E_\mu\left[\frac{x_j-m_j}{1-m_j^2} x_j f\right]=\E_\mu f.
\]
In the product with $b_i-b_i'$ the vertical term therefore drops
out, the pairs with $j\in I$ contribute $|h_{ij}|$ each, and a
higher term costs at most $(|C|-1)|h_C|$ in absolute value.
By \eqref{lay:far} and \eqref{lay:remainder},
\[
 \E_\mu[Z(b_i-b_i')]
    \ge A_i-\lambda/100-(3/e^2)A_i\ge\lambda/2,
 \qquad \E_\mu|b_i-b_i'|\ge\frac{\lambda}{4B}.
\]

\emph{Restricting to the patch.}
Let $m,m'$ be the respective conditional means of $x_i$ given
only the other patch spins. On any extension of those spins to the
two full layers,
\[
 |m-\tanh b_i|\le 2M_a e^{-2}e^{-a\ell},
 \qquad |m'-\tanh b_i'|\le 2M_a e^{-2}e^{-a\ell}.
\]
Indeed, $u_i$ is observed. Every term that can change with the
extension contains $i$ and has diameter at least $\ell$. The bound
on $U_a$ controls the oscillation of the field and $\tanh$ is
$1$-Lipschitz. Averaging over extensions for each law proves the
inequalities. Both laws give positive mass to every configuration,
so we may evaluate both bounds under $\mu$.
By \eqref{lay:tail} and $4M_a e^{-2}<1$ the combined error is at
most $\lambda/(16B)$. The derivative of $\tanh$ on $[-6\beta,6\beta]$
is at least $3/4$, hence
\[
 \E_p |m-m'|\ge \frac{3\lambda}{16B}-\frac{\lambda}{16B}
                =\frac{\lambda}{8B}.
\]
Write $p_-,p'_-$ for the marginals after omitting $x_i$. At each
conditioning configuration insert $p'_-m'$ between $p_- m$ and
$p_-m'$ and use $|m'|\le1$. Summing gives
\[
 \E_p |m-m'|\le\|p-p'\|_1+\|p_--p'_-\|_1
              \le4\operatorname{TV}(p,p').
\]
Indeed the first term bounds the sum of absolute differences of
the signed masses $p_-m$ and $p'_-m'$. This proves \eqref{lay:tv}.
The score $Z$ served only to prove separation. It need never be
computed from the observations.
\end{proof}

\subsection{Unknown exterior and finite sampling}\label{lay:testing}

\begin{proof}[Proof of Proposition~\ref{lay:upper}]
Enumerate the sign assignments in the free cube before the vertical
gauge. There are at most $N$, since the number of internal bonds is
at most $3(2S+1)^3$. Conditional on $J,\rho$, the actual overlaps
are independent samples from one patch law $p_*$. Among the
candidates is the restriction of $K_{uv}=J_{uv}\rho_u\rho_v$ to
the cube. It has the correct product. We first show that its patch
law $p_0$ satisfies
\begin{equation}\label{lay:exterior}
 \operatorname{TV}(p_0,p_*)\le\varepsilon/8.
\end{equation}

Fix the spins outside the cube in the actual gauged model. Couple
the resulting law inside to the matching free cube by single-site
heat bath updates, choosing the same uniform site and the same
uniform random number in both chains. A stationary coupling exists
on the finite state space, with the desired marginals by
irreducibility of each marginal chain. Write $d_v$ for the
stationary probability of disagreement at $v$. At an interior site
changing one neighbour changes the probability of spin $+1$ by at
most
\[
 \sup_{b'\in\R}\frac{\tanh(b'+\beta)-\tanh(b'-\beta)}{2}
     =\tanh\beta=t .
\]
Telescoping over differing neighbours and cancelling the probability
of no update at $v$ in the stationarity equation yields
$d_v\le t\sum_{w\sim v}d_w$. On the boundary use $d_v\le1$.
By induction, $d_v\le(6t)^n$ at distance at least $n$ from the
boundary. Every patch site is at distance at least $s$. A union
bound and averaging over the exterior now give
\[
 \operatorname{TV}(p_0,p_*)
 \le 2(2s+1)^2(6t)^s
 \le 3362(R+1)^2\beta^{10(R+1)}
 \le \varepsilon/8 .
\]
Here $6t\le\sqrt\beta$. For the last inequality divide by
$\varepsilon/8=\lambda/(256B)$ and use
$\lambda\ge\beta^{(9R+5)/4}$ and $(R+1)^4\le16^R$. The ratio
is at most
$3362\cdot256\cdot441\cdot16^R\beta^{(31R+35)/4}$,
which is below one at $R=1$ and decreasing.

For every ordered pair of candidates with patch laws $p,p'$,
take the event $\{\omega:p(\omega)>p'(\omega)\}$. Its probability
difference is $\operatorname{TV}(p,p')$. Select a candidate
minimizing the maximum absolute discrepancy between its event
probabilities and the empirical frequencies over this fixed family.
Break ties deterministically and return the selected product.

By Hoeffding's inequality and a union bound, conditional on $J,\rho$
all empirical frequencies are within $\varepsilon/8$ of their true
probabilities except with probability at most
\[
 2N^2\exp(-k\varepsilon^2/32)\le1/4
\]
for the choice \eqref{lay:sufficient}. On success, \eqref{lay:exterior}
gives discrepancy at most $\varepsilon/4$ for $p_0$. Every candidate
with opposite product has discrepancy at least $3\varepsilon/4$
on its comparison event with $p_0$, by Lemma~\ref{lay:patch}.
Thus the output is correct. Finally $B^2=O((R+1)^4)$ and
$\log(8N^2)=O((R+1)^3)$, giving the sample count in
\eqref{lay:sufficient}.
\end{proof}
\section{A Hellinger bound for the full boundary law}\label{sec:hell}

To bound the number of replicas from below, we give the estimator all but
one of the bond signs. The two possible values of the missing sign induce
two laws on a whole layer of spins. We will bound their distinguishability
by a sum over paths that reach the layer, uniformly in its area.

For probability laws $P,Q$ on a finite set, write
\[
 A(P,Q)=\sum_y\sqrt{P(y)Q(y)},\qquad
 D(P,Q)=1-A(P,Q)=\tfrac12\norm{\sqrt P-\sqrt Q}_2^2
\]
for their affinity and squared Hellinger distance. The square roots are
taken coordinate by coordinate.

Consider a finite loopless graph $G=(V,E)$ with Ising weight
\[
 \exp\biggl(\sum_{e=uv\in E} a_e\varepsilon_e \sigma_u\sigma_v
              +\sum_{v\in V}h_v\sigma_v\biggr).
\]
The strengths $a_e\ge 0$ and fields $h_v$ are fixed and finite, and the
signs $\varepsilon_e$ are independent and fair. For $i\in V$ and $S\subseteq V$,
let $P_i^\pm$ be the laws of $\sigma_S$ given $\sigma_i=\pm1$ at fixed signs.
Let $\Gamma_G(i,S)$ consist of the vertex-simple paths from $i$ stopped
at their first visit to $S$. Parallel edges give distinct paths. If $i\in S$,
only the path of length zero is counted.

\begin{theorem}[Opposite pins]\label{hell:main}
For every $G,i,S$ and choice of strengths as above,
\begin{equation}\label{hell:paths}
 \sup_{h\in\R^V}\E_{\varepsilon}D(P_i^+,P_i^-)
 \le \sum_{\gamma\in\Gamma_G(i,S)}
             \prod_{e\in\gamma}\tanh^2 a_e .
\end{equation}
\end{theorem}

For a fixed function $f(\sigma_S)\in[-1,1]$, Xu \cite[Theorem~2.1]{XuPath}
bounds the mean square of the half-difference of its expectations under
the two pins by the same path sum. Here the estimator can use
the revealed signs to choose how to distinguish the laws. We adapt
Xu's vertex deletion and Walsh expansion \cite[Lemma~3.1]{XuPath} to
the vector of square roots of the probabilities of all configurations
on $S$. The key estimate is uniform in the initial spin bias.

\begin{lemma}[Changing one field]\label{hell:field}
For $p(t)=e^t/(2\cosh t)$ and $M_t=p(t)P+(1-p(t))Q$, we have
\begin{equation}\label{hell:mix}
 D(M_{b+a},M_{b-a})\le \tanh^2 a\, D(P,Q)
 \qquad (b\in\R,\ a\ge 0).
\end{equation}
\end{lemma}

\begin{proof}
Fix $y$ and set $U=\sqrt{P(y)}$, $V=\sqrt{Q(y)}$.
Suppose first that $U,V$ are positive and distinct. Write
\[
 r=\tfrac12\log(U/V),\qquad C_\pm=\cosh(b\pm a),\qquad
 L_\pm=\cosh(b+2r\pm a).
\]
Then $M_{b\pm a}(y)=UVL_\pm/C_\pm$ and
$p(b+a)-p(b-a)=\sinh(2a)/(2C_+C_-)$.
Rationalizing the difference gives
\begin{align*}
 \frac{\bigl|\sqrt{M_{b+a}(y)}-\sqrt{M_{b-a}(y)}\bigr|}{|U-V|}
 &=\frac{(p(b+a)-p(b-a))(U+V)}
         {\sqrt{M_{b+a}(y)}+\sqrt{M_{b-a}(y)}}\\
 &=\frac{\sinh(2a)\cosh r}
   {\sqrt{C_+C_-}\bigl(\sqrt{C_-L_+}+\sqrt{C_+L_-}\bigr)} .
\end{align*}
Since
\[
 C_+C_-=\cosh^2 a+\sinh^2 b,\qquad
 C_\mp L_\pm=\cosh^2(b+r)+\sinh^2(r\pm a),
\]
the denominator is at least
$\cosh a\,(\cosh(r+a)+\cosh(r-a))=2\cosh^2 a\cosh r$.
Thus the difference of the square roots in absolute value is at most
$\tanh a\,|U-V|$. This also holds when $U=V$, and by continuity when
either entry vanishes. Squaring, summing over $y$ and dividing by two
proves \eqref{hell:mix}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hell:main}]
We induct on the number of vertices. If $i\in S$, the two laws have
disjoint supports and the empty path contributes one. If $i\notin S$
is isolated, both sides vanish.

Suppose now that $i\notin S$ has incident edge set $I\ne\varnothing$.
Delete $i$ to obtain $H=G-i$. Fix $h$ and temporarily fix the signs
in $H$, leaving the signs $\eta=(\varepsilon_e)_{e\in I}$ free.
When $\sigma_i=+1$, the induced field at $j\in V(H)$ is
\[
 w_j(\eta)=h_j+\sum_{e=ij}a_e\eta_e .
\]
Let $F(\eta)$ be the vector of square roots of the probabilities of
$\sigma_S$ in $H$ at this field. Then $\sqrt{P_i^+}=F(\eta)$ and
$\sqrt{P_i^-}=F(-\eta)$.

Write $\eta^{(e)}$ for $\eta$ with just sign $e$ reversed. In the
Walsh expansion
\[
 F(\eta)=\sum_{B\subseteq I}\widehat F(B)\prod_{e\in B}\eta_e ,
\]
reversing all signs changes the sign of precisely the terms with $|B|$
odd. Reversing sign $e$ changes the terms with $e\in B$. Orthogonality
therefore gives
\begin{align*}
 \E_\eta\norm{F(\eta)-F(-\eta)}_2^2
 &=4\sum_{|B|\ \mathrm{odd}}\norm{\widehat F(B)}_2^2\\
 &\le 4\sum_{B\subseteq I}|B|\,\norm{\widehat F(B)}_2^2\\
 &=\sum_{e\in I}\E_\eta\norm{F(\eta)-F(\eta^{(e)})}_2^2 .
\end{align*}

Fix $e=ij\in I$ and the other incident signs. Omit the contribution
of $e$ from $w(\eta)$ and call the resulting field $w^0$. In $H$ at
field $w^0$, let $P,Q$ be the laws of $\sigma_S$ given $\sigma_j=+1$
and $\sigma_j=-1$, respectively. Let $b$ be half the log odds of
$\sigma_j=+1$ against $\sigma_j=-1$. A field increment $t$ at $j$
multiplies the odds by $e^{2t}$ and leaves both conditional laws
unchanged. Thus the two choices of $\eta_e$ give the mixtures
$M_{b\pm a_e}$ of Lemma~\ref{hell:field}, even when $j\in S$. Hence
\[
 \tfrac12\norm{F(\eta)-F(\eta^{(e)})}_2^2
 \le \tanh^2 a_e\,D(P,Q).
\]

The log odds $b$ can depend on every sign in $H$, but the bound holds
for all $b$. The field $w^0$ depends only on $h$ and the other signs
incident to $i$. We may therefore average over the independent signs
in $H$ and apply the induction hypothesis at $j$ with $w^0$ fixed.
After averaging the remaining signs, the Walsh inequality yields
\[
 \E_\varepsilon D(P_i^+,P_i^-)
 \le \sum_{e=ij\in I}\tanh^2 a_e
       \sum_{\gamma\in\Gamma_H(j,S)}
          \prod_{f\in\gamma}\tanh^2 a_f .
\]
Prefixing $e$ gives each path in $\Gamma_G(i,S)$ exactly once, since
a continuation in $H$ cannot revisit $i$. This bound is independent
of $h$, giving the supremum in \eqref{hell:paths}.
\end{proof}

\subsection{Testing one bond from a distant layer}

Return to the cubic free box $G$ with zero field, independent fair
bonds $J_e\in\{-1,1\}$ and $0<\beta<\infty$. Choose an edge $uv$
of the target plaquette $\{0,1\}^2\times\{0\}$. For $R\ge 1$ let $S$
be the entire layer at height $R$ in the box. Put
\[
 x=\tanh^2\beta,\qquad
 W=\sum_{\gamma\in\Gamma_{G-u}(v,S)}x^{|\gamma|},\qquad
 \delta=x\min\{1,W\}.
\]

\begin{theorem}[Replica lower bound]\label{hell:oracle}
With $n=k+1$ replicas, every estimator of the plaquette sign from
the $k$ shared-reference overlaps at heights $R$ and $R+1$ has mean
error at least
\begin{equation}\label{hell:risk}
 \frac{1-\sqrt{1-(1-\delta)^{2n}}}{2}.
\end{equation}
This remains true if the estimator sees all bonds except $J_{uv}$ and,
in each replica, the spin at $u$ and all spins at heights at least $R$.
If $\delta=0$ the conditional plaquette sign is fair. Otherwise mean
error at most $1/4$ requires
\begin{equation}\label{hell:count}
 k+1\ge\frac{1}{8\delta}.
\end{equation}
\end{theorem}

\begin{proof}
Reveal $J'=(J_e)_{e\ne uv}$. Given $J'$, the plaquette sign is
$J_{uv}$ times a known sign. It suffices to test the two equally
likely values of $J_{uv}$ with $J'$ observed.

First consider a single replica. Under either hypothesis and for each
$J'$, the spin $\sigma_u$ is fair by global spin reversal. Condition
on $\sigma_u=s$ and delete $u$. The other bonds at $u$ induce fields
$s\beta J_{uj}$ at their neighbors $j\ne v$. The two hypotheses add
$\pm s\beta$ at $v$. Let $P_s,Q_s$ be the laws on $S$ in $G-u$ with
these other fields and with $\sigma_v$ pinned to $+1,-1$, respectively.
The two conditional layer laws are mixtures of $P_s,Q_s$ with
half log odds $b\pm s\beta$, where $b$ is the value before adding
the field at $v$. By \eqref{hell:mix} their squared Hellinger distance
is at most $xD(P_s,Q_s)$ for either sign of $s$.

For fixed $s$ and fixed other bonds at $u$, the induced fields are
independent of the bonds in $G-u$. These bonds retain their original
law because $s$ is fair for every disorder sample. By
\eqref{hell:paths} the average of $D(P_s,Q_s)$ over them is at most
$W$, and it is also at most one. With a common marginal for $s$,
the joint squared Hellinger distance is the mean of the conditional
distances, by summing first over the layer configurations. Moreover,
given $\sigma_S$ and $J'$, the spins strictly above $S$ have a common
conditional law under both hypotheses and both values of $s$.
Indeed every edge leaving the upper region meets $S$. Appending this
conditional law preserves affinity, since it sums to one for each
$\sigma_S$. Thus if $P_{J'},Q_{J'}$ are the laws of all the revealed
spins in one replica under the two hypotheses, then
\[
 \E_{J'}D(P_{J'},Q_{J'})\le x\min\{1,W\}=\delta .
\]

The raw replicas are independent given $J'$ and the missing bond.
Their conditional affinities multiply. Including the single common
copy of $J'$ in the observation then gives joint laws $\mathcal P$
and $\mathcal Q$ with affinity
\[
 A(\mathcal P,\mathcal Q)
 =\E_{J'}\bigl[(1-D(P_{J'},Q_{J'}))^n\bigr]
 \ge (1-\delta)^n
\]
by convexity. This order of taking products and averaging accounts
for the shared disorder. All the overlaps with replica zero can be
computed from these observations.

By Cauchy--Schwarz applied to the difference and sum of square roots,
\[
 \norm{\mathcal P-\mathcal Q}_{\mathrm{TV}}
 \le \tfrac12\norm{\sqrt{\mathcal P}-\sqrt{\mathcal Q}}_2
             \norm{\sqrt{\mathcal P}+\sqrt{\mathcal Q}}_2
 =\sqrt{1-A(\mathcal P,\mathcal Q)^2}.
\]
With equal priors the minimum error is half the sum of the pointwise
minima of the two probabilities, hence half of one minus total
variation. This proves \eqref{hell:risk}. At $\delta=0$ the two laws
coincide. For positive $\delta$, error at most $1/4$ forces
\[
 \tfrac14\le 1-(1-\delta)^{2n}\le 2n\delta ,
\]
which gives \eqref{hell:count}.
\end{proof}

\begin{corollary}\label{hell:rate}
Let $c_m$ count the $m$-step self-avoiding walks from the origin in
$\Z^3$ and let $\mu_3=\limsup_{m\to\infty}c_m^{1/m}$.
If $\mu_3\tanh^2\beta<1$, then for each $\mu_3<y<1/x$,
\begin{equation}\label{hell:exponential}
 k_*(\beta,R)+1\ge\frac{1-xy}{8x C_y}(xy)^{-R},
 \qquad C_y=\sup_{m\ge 0}c_m y^{-m}<\infty .
\end{equation}
\end{corollary}

\begin{proof}
Every path counted in $W$ starts at height zero and takes at least
$R$ steps. Ignoring the box, the deleted vertex and the first-hit
restriction gives
\[
 W\le\sum_{m\ge R} c_m x^m
 \le C_y\frac{(xy)^R}{1-xy}.
\]
The definition of $\mu_3$ gives $c_m\le y^m$ for all sufficiently
large $m$. Thus $C_y$ is finite. Since $\delta\le xW$, the bound
\eqref{hell:count} gives \eqref{hell:exponential} uniformly in the
box and hence for any fixed observation patch.
\end{proof}

In particular the exponential bound holds at $x=1/5$. To see this,
consider the three steps following any step in direction $d$.
Of the $5^3$ nonbacktracking choices, the four triples
$(e,-d,-e)$ with $e$ perpendicular to $d$ close a square.
Thus for $m=1+3q+r$ with $0\le r<3$ we have
$c_m\le 6\cdot121^q\cdot5^r$, giving $\mu_3\le 121^{1/3}<5$.
\section{Inverting the layers without pinning spins}
\label{inv:section}

Write $P=\{(0,0),(1,1)\}$ for two opposite corners of the target
plaquette, in horizontal coordinates. Let $\mathcal B_s(p)$ be the
horizontal $\ell^1$ ball of radius $s$ about $p$ and put
$\mathcal B_s(P)=\bigcup_{p\in P}\mathcal B_s(p)$.

\begin{theorem}[Two-layer inversion]\label{inv:upper}
Fix $0<\beta<\infty$ and an integer $R\ge 1$ in the zero-field
cubic model with independent fair bond signs. To predict the product
of the four bonds around $\{0,1\}^2$ at height zero with mean error
at most $1/4$, it suffices to observe the shared-reference overlaps on
\[
  \bigl(\mathcal B_{R+1}(P)\times\{R\}\bigr)
  \cup \bigl(\mathcal B_R(P)\times\{R+1\}\bigr).
\]
The number of overlaps can be chosen with
\begin{equation}\label{inv:rate}
  \log k \le C_\beta R^3+O_\beta(R^2),
\end{equation}
where
\begin{align}
 C_\beta &= \tfrac43\log\coth\beta
              +\tfrac83\inf_{0<\alpha\le 1} g_\beta(\alpha),
              \label{inv:coefficient}\\
 g_\beta(\alpha) &=
  (\alpha^{-1}-1)\log 2
  +\tfrac{3}{\alpha}\log\cosh(\alpha\beta)-\log\cosh\beta.
              \notag
\end{align}
The same rule works in every free rectangular box containing
$\mathcal B_{R+1}(P)\times[-1,R+1]$.
\end{theorem}

The radius $R+O(1)$ and the order $\exp(O_\beta(R^3))$ already
follow by tracking the costs in Xu's layer inversion and shrinking
squares \cite[Lemma~3.1 and Proposition~4.1]{XuTomo}. With $R$ steps,
the squares and their one-site buffers have radius at most $R+O(1)$
in the sup norm. Each step uses a table on $O(R^2)$ sites. By the
single-spin bound in \cite[Eq.~(4)]{XuTomo}, all entries and
conditioning probabilities in the exact tables are at least
$\exp(-O_\beta(R^2))$.

To see how the sample bound follows, write one step of Xu's
inversion as $v=\mathcal M^{-1}(\pi/w)$, where $\pi$ is the conditional
probability vector, $w$ the vector of visible Boltzmann weights and
$\mathcal M$ the tensor transfer matrix. The weights and their reciprocals,
and the $\ell^1$ operator norms of $\mathcal M$ and $\mathcal M^{-1}$, are at most
$\exp(O_\beta(R^2))$. Since $v$ is positive, its normalizing sum
is $\norm{v}_1\ge \norm{\pi/w}_1/\norm{\mathcal M}_{1\to 1}
\ge\exp(-O_\beta(R^2))$. Thus each conditioning, inversion and
normalization amplifies sufficiently small table errors by at most
$\exp(O_\beta(R^2))$ with the signs fixed. The same estimates on
the log odds preserve Xu's uniform sign margin for errors below
$\exp(-c_\beta R^2)$ with $c_\beta$ large enough. Iterating over
$R$ steps gives a sufficient initial tolerance of
$\exp(-O_\beta(R^3))$. Estimating the $\exp(O(R^2))$ entries to
this accuracy by empirical frequencies gives the stated order.

We give an explicit bound by applying the inverse to a signed test
function. This lets us sum over the boundary spins at each step.
A single partition function on the deleted sites will control both
the size of the test and the loss in its mean.

\subsection{A local test for the visible bonds}

Condition on the bonds $J$ and the whole reference replica $\rho$.
Following Xu's reference gauge \cite[Section~2]{XuTomo}, take
$\gamma_x=\rho_x$ at heights at least $R$. Extend the gauge down
each column by setting $\gamma_y=\gamma_xJ_{xy}$ when $y$ is just
below $x$ and $x$ has height at most $R$. In the variables
\[
   \eta_x=\gamma_x\sigma_x,
   \qquad K_{xy}=\gamma_x J_{xy}\gamma_y,
\]
the $k$ nonreference replicas are independent Gibbs samples with
bonds $K$. Their observed spins are the overlaps. All vertical bonds
from height $R$ down have sign $+1$, and products around closed
circuits are unchanged. The decoder need not know $\gamma$.

Consider a site $p$ with $r\in\{4,5\}$ visible neighbors $U$ and
one further neighbor $p_*$ below it. We allow vertex deletions and
leave all remaining spins free. Set
\[
  t=\tanh\beta,\qquad \delta=(1+e^{12\beta})^{-1},\qquad
  b=\beta^{-1}\operatorname{arctanh}\bigl(t\tanh(5\beta)\bigr)<1.
\]
For $r=4,5$ define
\begin{align*}
  a_r &= \tanh\bigl(\beta(r-b)\bigr), &
  d_r &= \tanh\bigl(\beta(r-2+b)\bigr),\\
  c_r &= (a_r+d_r)/2, &
  m_\beta &= \min_{r=4,5}\delta^r(a_r-d_r)/4>0.
\end{align*}

\begin{lemma}\label{inv:score}
For each $h\in\{-1,1\}^U$ the test
\[
  f_{p,h}=\mathbf 1_{\{\eta_U=h\}}\,(\eta_p-c_r)/2
\]
has absolute value at most one. Its mean is at least $m_\beta$ if
$h=h^*:=(K_{pu})_{u\in U}$ and at most $-m_\beta$ otherwise.
\end{lemma}

\begin{proof}
Use the hidden-neighbor estimate of
Xu \cite[Lemma~2.1]{XuTomo}. Delete $p$ and let $u$ be the mean of
$\eta_{p_*}$ in the resulting graph given $\eta_U=h$. Conditioning
on its at most five remaining neighbors gives $|u|\le\tanh(5\beta)$.
Reinserting $p$ with spin $s$ gives relative weight
$\exp(\beta s h^*\cdot h)(1+s t K_{pp_*}u)$, so
\[
 \E[\eta_p\mid\eta_U=h]
 =\tanh\bigl(\beta h^*\cdot h+
                   \operatorname{arctanh}(t K_{pp_*}u)\bigr).
\]
This is at least $a_r$ for $h=h^*$ and at most $d_r$ for any
mismatch, which lowers the dot product by at least two. Either value
of a spin has probability at least $\delta$ given all other spins,
hence also given any subset of them. The chain rule gives
$\Prob(\eta_U=h)\ge\delta^r$. Centering at $c_r$ and dividing by
two now gives the claimed margin.
\end{proof}

\subsection{Moving the tests to the observed layers}

At depth $j=0,\ldots,R$, test every site with horizontal coordinate
$p\in\mathcal B_{R-j}(P)$ at height $R-j$. We use $p$ also for the
site when its height is understood. At depth zero the four horizontal
neighbors and the upper neighbor are observed, so we use the tests
with $r=5$ directly.

For each site at depth $j\ge 1$ form a separate sequence of graphs.
At height $R-i$ delete the diamond
\[
   S_i=\mathcal B_{j-i}(p)\times\{R-i\},
   \qquad 0\le i<j.
\]
Let $\mu_i,Z_i$ be the Gibbs law and partition function with
$S_0,\ldots,S_{i-1}$ deleted. Thus $\mu_0$ is the original gauged
law. In $\mu_j$ the upper neighbor of $p$ is gone, leaving the four
horizontal neighbors and the one below. The test with $r=4$ uses
only spins directly below $S_{j-1}$.

For $i<j$ the horizontal projection of $S_i$ lies in
$\mathcal B_{R-i}(P)$ by the triangle inequality. Thus all its
incident horizontal signs, and the upper signs when $i=0$, are
available from earlier depths. For $i>0$ all upward edges from $S_i$
have disappeared. Let $w_i$ be the Boltzmann factor for the
horizontal edges touching $S_i$, counting each once, together with
all upward edges from $S_0$ when $i=0$. The horizontal neighbors
needed by $w_i$ lie directly below $S_{i-1}$ for $i>0$. At $i=0$
all the spins in $w_0$ are observed.

Use the stochastic normalization of Xu's transfer matrix
\cite[Lemma~3.1]{XuTomo},
\[
 Q(a,b)=\frac{e^{\beta ab}}{2\cosh\beta}=\frac{1+tab}{2},
 \qquad Q^{-1}(a,b)=\frac{1+ab/t}{2},
 \qquad a,b\in\{-1,1\}.
\]
Starting with $F_j=f_{p,h}$, define successively for $i=j-1,\ldots,0$
\begin{equation}\label{inv:lift}
   F_i=w_i^{-1}\sum_v
   (Q^{-1})^{\otimes |S_i|}(s,v) F_{i+1}(v),
   \qquad s=\eta_{S_i}.
\end{equation}
Here $v$ ranges over assignments to the sites immediately below
$S_i$. The support observations above ensure that $F_{i+1}$ depends
only on these sites. In particular $F_0$ can be evaluated on the
observed patch.

In the numerator of $\E_{\mu_i}F_i$ the factor $w_i$ cancels.
With the actual spins $v'$ below $S_i$ held fixed, the remaining
edges incident to $S_i$ supply
$(2\cosh\beta)^{|S_i|}Q^{\otimes |S_i|}(s,v')$. Summation over $s$
identifies $v$ with $v'$ because $Q$ is symmetric. Consequently
\[
 Z_i\E_{\mu_i}F_i
  =(2\cosh\beta)^{|S_i|} Z_{i+1}\E_{\mu_{i+1}}F_{i+1}.
\]
Writing $V_j=\sum_{i<j}|S_i|$, we obtain
\begin{equation}\label{inv:expectation}
 \E_{\mu_0} F_0=A^{-1}\E_{\mu_j}f_{p,h},
 \qquad A=\frac{Z_0}{(2\cosh\beta)^{V_j}Z_j}>0.
\end{equation}
The decoder uses only the sign of an empirical mean of $F_0$.
It needs neither $A$ nor any intermediate probabilities. The graphs
can vary with $p$ because the signs passed from one depth to the
next all refer to the same gauge.

\subsection{A common bound for the inverse and the normalization}

Let $C=\bigcup_{i<j}S_i$ with all its internal edges. Put
$n_s=2s^2+2s+1$ for $s\ge 0$ and write
\begin{align*}
 V_j &=\sum_{s=1}^j n_s, & D_j &= V_j-n_j,\\
 H_j &=\sum_{s=1}^j 4s^2, & B_j &= n_j+\sum_{s=1}^j(8s+4).
\end{align*}
A diamond of radius $s$ has $n_s$ sites and $2s+1$ nonempty rows
in either direction. It therefore has $n_s-(2s+1)=2s^2$ edges
parallel to each horizontal axis and $4n_s-8s^2=8s+4$ horizontal
edges leaving it. Thus $H_j$ counts the internal horizontal edges,
and $B_j$ counts the remaining edges in the weights $w_i$, including
the $n_j$ upward edges. The $n_j$ columns of $C$ have $D_j$ internal
vertical edges. Each column also has a final downward edge leaving
$C$.

Define a probability law $\pi$ on $C$ by choosing the top spins
independently and uniformly and sampling down each column
independently with transition matrix $Q$. Let $G$ denote the sum of
$K_{xy}\eta_x\eta_y$ over internal horizontal edges. Then
\begin{align}
 W_C&:=\E_\pi e^{\beta G}=\E_\pi e^{-\beta G}\notag\\
    &=2^{-V_j}(\cosh\beta)^{-D_j}
      \sum_{\sigma\in\{-1,1\}^C}
      \exp\biggl(\beta\sum_{xy\subset C}J_{xy}\sigma_x\sigma_y\biggr),
      \label{inv:partition}
\end{align}
where the last sum in the exponent runs over all internal edges.
Indeed, reversing every column whose horizontal coordinates have
even sum preserves $\pi$ and changes $G$ to $-G$. The internal
vertical Boltzmann factors are already in $\pi$. Undoing the gauge
in the free spin sum gives the second line. In particular $W_C$
depends only on the original internal bonds, even though the gauge
depends on the reference.

\begin{lemma}\label{inv:comparison}
For each test at depth $j\ge 1$,
\begin{align}
 A &\le e^{\beta B_j}(1+t)^{n_j}W_C, \label{inv:A}\\
 \norm{F_0}_\infty &\le t^{-V_j}e^{\beta B_j}2^{n_j}W_C.
 \label{inv:norm}
\end{align}
\end{lemma}

\begin{proof}
For $A$ in \eqref{inv:expectation}, first fix the exterior spins
under $\mu_j$. The sum over $C$ has one factor $w_i$ per level and
one factor $Q$ for each downward edge from $C$. The $B_j$ edges
leaving $C$ in the $w_i$ contribute at most $e^{\beta B_j}$. The
$n_j$ final downward edges have fixed lower spins and each contributes
at most $(1+t)/2$. The internal $Q$ factors times $2^{-n_j}$ give
$\pi$. The remaining sum is therefore $2^{n_j}W_C$, proving
\eqref{inv:A} after averaging over the exterior.

For \eqref{inv:norm}, expand \eqref{inv:lift} and use
$|Q^{-1}(a,b)|=Q(a,b)/t$, at a cost of $t^{-V_j}$. Bound the last
test by one in absolute value and the factors for all $B_j$ exterior
edges in $w_i^{-1}$ by $e^{\beta B_j}$ in total. Only now can we
sum each final downward $Q$ factor to one over its dummy lower spin.
The internal factors give the expectation of $e^{-\beta G}$ under
$\pi$ conditional on the observed top assignment. That assignment
has probability $2^{-n_j}$, so positivity bounds this expectation
by $2^{n_j}W_C$.
\end{proof}

\subsection{The number of samples}

Write $V,D,H,B,n$ for $V_R,D_R,H_R,B_R,n_R$. The two balls at
each depth give at most $M=2(1+V)$ site tests in total. Each site
has at most $32$ candidate vectors, so there are at most $N=32M$
scores. For $0<\alpha\le 1$ put
\begin{align}
 L_\alpha &=(8M)^{1/\alpha}2^{(1/\alpha-1)V}
       \frac{(\cosh(\alpha\beta))^{(H+D)/\alpha}}{(\cosh\beta)^D},
       & L&=\min\{e^{\beta H},L_\alpha\}. \label{inv:L}
\end{align}

\begin{proposition}\label{inv:samples}
In Theorem~\ref{inv:upper} one may take
\begin{equation}\label{inv:k}
 k=\left\lceil
   2m_\beta^{-2}\log(8N)\,t^{-2V}e^{4\beta B}
   [2(1+t)]^{2n}L^4
   \right\rceil .
\end{equation}
Replacing $L$ by $e^{\beta H}$ gives error at most $1/8$
conditional on every choice of bonds and reference.
\end{proposition}

\begin{proof}
Always $W_C\le e^{\beta H_j}$. For the other bound, use
subadditivity of the power $\alpha$ on the spin sum in
\eqref{inv:partition}. For fixed $\sigma$, the independent fair
bonds contribute one factor $\cosh(\alpha\beta)$ per internal edge
after averaging. Thus
\[
  \E_J W_C^\alpha
  \le 2^{(1-\alpha)V_j}
     (\cosh(\alpha\beta))^{H_j+D_j}(\cosh\beta)^{-\alpha D_j}.
\]
The right side is nondecreasing in $j$. Indeed, writing
$V_j=n_j+D_j$ gives a factor for each internal vertical edge of
\[
  \frac{2^{1-\alpha}\cosh(\alpha\beta)}{(\cosh\beta)^\alpha}
  =\frac{e^{\alpha\beta}+e^{-\alpha\beta}}
          {(e^\beta+e^{-\beta})^\alpha}\ge 1
\]
by subadditivity. The other factors are also at least one.
Markov's inequality with the bound at $j=R$ gives
$\Prob_J(W_C>L_\alpha)\le 1/(8M)$. With probability at least
$7/8$ over $J$, every set $C$ used by the decoder therefore
satisfies $W_C\le L$. This event works for every reference.

Fix such bonds and any reference. For the moment evaluate all
scores using the true signs from preceding depths. Each $F_0$ is
then a fixed function of one sample. Its mean has the sign prescribed
by Lemma~\ref{inv:score} and magnitude at least $m_\beta/A$ by
\eqref{inv:expectation}. At depth zero use $A=1$ and $F_0=f_{p,h}$.
By \eqref{inv:A} and \eqref{inv:norm},
\[
 A\norm{F_0}_\infty\le
    t^{-V}e^{2\beta B}[2(1+t)]^n L^2 .
\]
This also covers depth zero since $L\ge 1$. The one-sided Hoeffding
bound for $k$ independent samples gives probability at most
\[
 \exp\biggl(-\frac{k m_\beta^2}{2(A\norm{F_0}_\infty)^2}\biggr)
 \le \frac{1}{8N}
\]
that the empirical mean fails to have the required strict sign.
Thus all these empirical signs are correct except with conditional
probability at most $1/8$.

The actual decoder reuses the same $k$ samples throughout. At each
site it selects the unique vector with positive empirical mean,
using signs obtained earlier to compute \eqref{inv:lift}. On any
ambiguity or inconsistency it can output $+1$ for the target.
On simultaneous success of the fixed tests, induction on depth shows
that every selected vector is correct. At depth $R$ the two sites in
$P$ give all four gauged edge signs. Multiplying them gives the original
bond product. Adding the two error bounds proves the assertion.
With the deterministic bound $e^{\beta H}$ the first error is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{inv:upper}]
We have $V=\tfrac23R^3+O(R^2)$, $D=V+O(R^2)$,
$H=2V+O(R^2)$ and $n+B=O(R^2)$. Using $L\le L_\alpha$ in
\eqref{inv:k} gives, for fixed $\alpha$,
\[
 \log k\le 2V\log\coth\beta+4Vg_\beta(\alpha)
                       +O_{\beta,\alpha}(R^2).
\]
To choose $\alpha$ independently of $R$, let $x_0>0$ solve
$3(x_0\tanh x_0-\log\cosh x_0)=\log 2$. The function
$x\tanh x-\log\cosh x$ increases strictly from zero to $\log 2$ on
the positive half-line, with derivative $x/\cosh^2x$. At
$x=\alpha\beta$ we have
\[
 \alpha^2g'_\beta(\alpha)
 =3(x\tanh x-\log\cosh x)-\log 2.
\]
Hence the minimizer is $\min\{1,x_0/\beta\}$ and the minimum is
\[
 \begin{cases}
    2\log\cosh\beta, & \beta\le x_0,\\
    3\beta\tanh x_0-\log 2-\log\cosh\beta, & \beta>x_0.
 \end{cases}
\]
This proves \eqref{inv:rate} with \eqref{inv:coefficient}. The
change of formula concerns the moment estimate alone. The bound
does not address the optimal sample count or computation time.
\end{proof}

\section{A linear lower bound from translated targets}
\label{inv:cutsection}

A single decoding guarantee can be used many times when it holds
at translated plaquettes in the same box. We group the targets into
blocks of $R$ layers. Their observations lie inside nested prisms.
Information from the top face of these prisms can be counted once
for all blocks together.

Fix $0<\beta<\infty$, $R\ge 1$ an integer and $m=k+1$ replicas.
The target based at $(x,y,z)$ is the bond product around the
horizontal square with opposite corners $(x,y,z)$ and
$(x+1,y+1,z)$. Allow a decoder to see all $m$ raw spins at each
site in a finite horizontal envelope translated by $(x,y)$ at heights
$z+R$ and $z+R+1$. This includes any rule using the $k$ overlaps.
For $0\le u\le 1$ write
\[
 h_2(u)=-u\log_2 u-(1-u)\log_2(1-u),
 \qquad
 \lambda_\beta=1-h_2\bigl((1+e^{12\beta})^{-1}\bigr),
\]
with $0\log_2 0=0$.

\begin{theorem}[Information across the boundary]\label{inv:cut}
Suppose that for arbitrarily large integers $M$ and then arbitrarily
large $n$, the targets based in
\[
  [1,n]^2\times[0,MR-1]
\]
admit decoders in one common joint law with mean error at most
$p\le 1/2$, averaged over the target placements, bonds and sampling.
Vanishing slack in this bound is allowed. The rules may depend on
the placement and box. The common envelope stays fixed as $n$
increases and may depend on $R$ and $k$.

In finite volume take independent fair bond signs and, given these
signs, independent zero-field Gibbs replicas. The free box or torus
must contain the prisms below and their nearest neighbors without
identifications. One may also use
an infinite joint law with the same bond marginal and the product
Gibbs specification. That is, given all bonds and all exterior
spins of a finite region, the interiors of the replicas have
independent Gibbs laws with their respective boundary spins.
Then
\begin{equation}\label{inv:linear}
  R[1-h_2(p)]\le (k+1)\lambda_\beta.
\end{equation}
In particular, for error at most $1/4$ one needs
$k\ge R[1-h_2(1/4)]/\lambda_\beta-1$.
\end{theorem}

\begin{proof}
Use entropy $H$ and mutual information $I$ in bits. Enlarge the
horizontal envelope to $[-L,L]^2$ with $L\ge 1$ an integer, and let
$A=[1-L,n+L]^2$ and $N=n+2L$. All intervals here are lattice
intervals. For $0\le j<M$ let $T_j$ be the vector of $n^2R$ targets
with $x,y\in[1,n]$ and $jR\le z<(j+1)R$.

These target bits are independent and fair. Indeed, in any nonempty
product of distinct targets, select a represented layer and in that
layer a selected square with minimal $y$. Its $x$-directed edge at
this $y$ occurs exactly once. The product therefore has zero
expectation. All nonconstant binary Fourier coefficients vanish,
which gives the uniform joint law.

Let $b=(M+1)R$ and form the nested prisms
\[
 D_j=A\times[(j+1)R,b],\qquad -1\le j<M.
\]
Denote by $W_j$ the bonds on edges with at least one endpoint in
$D_j$. For $j\ge 0$ let $Y_j$ be all replica spins inside $D_j$.
The observations for $T_j$ lie between heights $(j+1)R$ and
$(j+2)R$, so $Y_j$ contains them. The target bonds are horizontal
and lie strictly below $D_j$, giving $T_j$ independent of $W_j$.
At the same time $W_{j-1}$ determines both $W_j$ and $T_j$.

Let $C$ be the spins of all replicas on the common exterior top face
$A\times\{b+1\}$. Write $E_j$ for the spins at the other external
vertex neighbors of $D_j$. The bottom face and four side strips
have altogether
\[
  s_j=N^2+4N\bigl((M-j)R+1\bigr)
\]
sites. Given all bonds and all exterior spins, the conditional law of
$Y_j$ depends only on $(W_j,C,E_j)$. Since $T_j$ is determined by
the bonds, $Y_j$ and $T_j$ are conditionally independent given this
triple. This uses only the specification in a finite prism.

For any finite list $B$ of distinct spin coordinates, let $Z$ consist
of bond information and spin coordinates disjoint from $B$. Then
\begin{equation}\label{inv:entropy}
   H(B\mid Z)\ge |B|(1-\lambda_\beta).
\end{equation}
In each term of the entropy chain rule condition further on all
bonds and every spin coordinate except that one. By the product
specification the remaining spin sees a field of magnitude at most
$6\beta$, so either value has probability at least
$(1+e^{12\beta})^{-1}$. This proves \eqref{inv:entropy}.
In particular,
\[
 I(T_j;E_j\mid W_j,C)
 =H(E_j\mid W_j,C)-H(E_j\mid W_j,C,T_j)
 \le m\lambda_\beta s_j.
\]

Data processing, the chain rule and independence of $T_j$ and $W_j$
now give
\begin{align*}
 I(T_j;Y_j)
 &\le I(T_j;W_j,C,E_j)\\
 &\le H(C\mid W_j)-H(C\mid W_j,T_j)+m\lambda_\beta s_j\\
 &\le H(C\mid W_j)-H(C\mid W_{j-1})+m\lambda_\beta s_j .
\end{align*}
The last inequality uses that $W_{j-1}$ determines $(W_j,T_j)$.
Summing over $j$, the differences telescope to
$H(C\mid W_{M-1})-H(C\mid W_{-1})\le m\lambda_\beta N^2$
by \eqref{inv:entropy}.

For each bit in $T_j$, use an optimal deterministic prediction
from $Y_j$. Its error $e$ is at most $1/2$ and no larger than the
error of the given rule, even if that rule is randomized. The
prediction and the error indicator determine the bit, so its
conditional entropy given $Y_j$ is at most $h_2(e)$. By independence
of the bits, subadditivity of conditional entropy, and concavity
and monotonicity of $h_2$ on $[0,1/2]$, we get
\begin{align*}
 M n^2R[1-h_2(p)]
 &\le \sum_{j=0}^{M-1} I(T_j;Y_j)\\
 &\le m\lambda_\beta\biggl[(M+1)N^2+
       4N\sum_{j=0}^{M-1}\bigl((M-j)R+1\bigr)\biggr].
\end{align*}
With slack $\varepsilon$ in the error bound use
$\min\{1/2,p+\varepsilon\}$ in place of $p$.
Divide by $Mn^2$ and take $n$ arbitrarily large at fixed $M,R,L$.
The side term vanishes and $N^2/n^2\to 1$. Taking $M$ arbitrarily
large and using continuity of $h_2$ gives \eqref{inv:linear}.
\end{proof}

\subsection{When the translated estimates hold}

For the free-box criterion defining $k_*(\beta,R)$, suppose the
guarantee holds at the fixed target in every rectangular box with
all faces sufficiently far from it. For each $M,n$ take one large
box with that much padding around every placement and room for the
prisms and their neighbors. Translate the box separately for each
placement to put the target at the origin. The guarantee applies to
each translated box. Translating the rules back gives the required
estimates in a single law. Thus \eqref{inv:linear} applies with
$k=k_*(\beta,R)$ and $p=1/4$ under this uniformity assumption.

For sufficiently large tori one target suffices by translation
symmetry. The same is true in a translation-invariant infinite joint
law with the specified conditionals. Such conditionals hold in any
joint weak limit of finite boxes with faces receding to infinity.
Indeed the identities for the conditional kernel against any finite
bond and exterior spin cylinder involve only finitely many
coordinates, so they pass to the limit. These cylinders determine
the conditional law. The iid bond marginal passes to the limit as
well. Independence of the infinite replicas conditional on the
bonds alone is unnecessary.

A guarantee restricted to the centers of free boxes gives only one
placement in each law. Translating a centered box moves its center
along with the target. One sufficient additional hypothesis is a
translation-invariant joint subsequential limit along boxes with
the guarantee. For observations $Y$ on the fixed finite envelope
and target sign $T$, the optimal error is
\[
  \sum_y \min\{\Prob(Y=y,T=1),\Prob(Y=y,T=-1)\}.
\]
This finite sum is continuous under joint weak convergence, even
when the original rules vary with the box. Thus the same error
bound holds in that limit and transfers to every translate.
Centering alone does not give the simultaneous estimates used by
Theorem~\ref{inv:cut}.
\section*{AI assistance}
AI tools contributed to proof development, literature searches, drafting and informal verification. Separate AI agents checked the arguments. These checks are preliminary and provide neither peer review nor formal verification.

\end{document}